\documentclass[a4paper,11pt,reqno]{amsart}

\usepackage{amsmath,amssymb,amsthm} 
\usepackage{mathtools} 
\usepackage{stmaryrd} 
\SetSymbolFont{stmry}{bold}{U}{stmry}{m}{n}
\usepackage{pifont}
\usepackage{mathcomp} 
\usepackage{type1cm} 
\usepackage{bm} 
\usepackage{geometry} 

\usepackage{graphicx} 

\usepackage{framed} 
\usepackage[normalem]{ulem} 
\usepackage{cancel} 
\usepackage{enumitem} 

\usepackage{float} 
\usepackage[all]{xy} 

\usepackage{longtable} 

\usepackage[hidelinks,driverfallback=dvipdfmx]{hyperref} 
 
\usepackage{arydshln}

\numberwithin{equation}{section}

\allowdisplaybreaks[2] 

\DeclareMathOperator{\ord}{ord} 
 
\DeclareMathOperator{\Gal}{Gal} 
\let\Re\relax 
\DeclareMathOperator{\Re}{Re} 
\let\Im\relax 
\DeclareMathOperator{\Im}{Im}

\newcommand{\Z}{\mathbb{Z}} 
\newcommand{\Q}{\mathbb{Q}} 
\newcommand{\Qtr}{\mathbb{Q}^{\mathrm{tr}}} 
\newcommand{\Qab}{\mathbb{Q}^{\mathrm{ab}}} 
\newcommand{\QB}{\overline{\mathbb{Q}}} 
\newcommand{\R}{\mathbb{R}} 
\newcommand{\C}{\mathbb{C}}

\newcommand{\Llr}{\Longleftrightarrow}

\renewcommand{\phi}{\varphi}

\renewcommand{\O}{\mathcal{O}}

\renewcommand{\Pr}{\mathbb{P}}

\newtheorem{Theorem}{Theorem}[section] 
\newtheorem{Proposition}[Theorem]{Proposition} 
\newtheorem{Lemma}[Theorem]{Lemma} 
\newtheorem{Corollary}[Theorem]{Corollary}

\newtheorem{Fact}[Theorem]{Fact} 
\theoremstyle{definition}
 
\newtheorem{Remark}[Theorem]{Remark} 
\newtheorem{Example}[Theorem]{Example} 

\newtheorem*{aiusestatement}{AI use statement}
\theoremstyle{plain}

\begin{document}

\title{Beyond Julia Robinson's dream}
\author{Masao Okazaki}
\date{}
\hypersetup{pdftitle={Beyond Julia Robinson's dream},pdfauthor={Masao Okazaki}}

\begin{abstract}
We prove a uniform DPRM-type theorem for all subrings of $\O_{\Qtr(i)}$.
In particular, $\Z$ is uniformly Diophantine over these subrings and hence Hilbert's tenth problem is undecidable over each of them.
In the proof, we estimate the change in the Weil height under quadratic transformations of the projective plane.
\end{abstract}

\maketitle

\section{Introduction}\label{intro}

For many years, Julia Robinson made the same wish on her birthday.
She wished that Hilbert's tenth problem over $\Z$ would be solved.
In February 1970, she learned that the answer was negative.
Her own work was essential to the proof.
On her birthday in December 1970, she started to blow out the candles on her cake.
She stopped because she realized that her wish had already come true \cite[pp.~18--19]{Reid}.

Robinson's conjecture in Section~\ref{history} concerns first-order undecidability for rings of integers of totally real fields.
We prove that even Hilbert's tenth problem is undecidable over every subring of $\O_{\Qtr(i)}$.

Let $\QB$ be the algebraic closure of $\Q$ in $\C$ and $i=\sqrt{-1}$.
Let $\Qtr$ be the field of all \emph{totally real} numbers, that is, the elements of $\QB$ whose conjugates over $\Q$ are all real.
For a field $K\subseteq\QB$, let $\O_K$ be its ring of integers.
Put
\[
 F=\Qtr(i),\qquad A=\O_F,\qquad \Z^{\mathrm{tr}}=\O_{\Qtr}.
\]
All subrings contain $1$.
We do not assume that they are integrally closed.

Let $\Z\subseteq R\subseteq A$ and $n\ge1$.
We call $S\subseteq R^n$ \emph{Diophantine over $R$} if there exist $m\ge0$ and $P\in\Z[X_1,\ldots,X_n,Y_1,\ldots,Y_m]$ such that
\begin{equation}\label{uniform}
 \bm x\in S\quad\Llr\quad
 P(\bm x,\bm y)=0\ \text{for some }\bm y\in R^m
 \qquad(\bm x\in R^n).
\end{equation}
We call $\bm y$ a \emph{witness}.
We always use integer coefficients.

We call $S\subseteq A^n$ \emph{computably enumerable} if an algorithm lists exactly its elements.
We allow repetitions.
We specify algebraic numbers as in Section~\ref{basic}.
We call $S$ \emph{Galois invariant} if $\sigma(S)=S$ for every $\sigma\in\Gal(\QB/\Q)$.
Here $\sigma$ is an automorphism of $\QB$ fixing $\Q$.
It acts on all entries of a tuple at once.
We have $\sigma(A)=A$ since $\sigma(\Qtr)=\Qtr$, $\sigma(i)=\pm i$ and $\sigma$ preserves integrality.

\begin{Theorem}\label{main}
Let $n\ge1$ and $S\subseteq A^n$.
Then the following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $S$ is computably enumerable and Galois invariant.
\item $S$ is Diophantine over $A$ with integer coefficients.
\item One polynomial over $\Z$ defines $S\cap R^n$ over every subring $R$ of $A$ in the sense of \eqref{uniform}.
\end{enumerate}
Moreover, in \textup{(iii)}, for every $\bm x\in S$ we can take all entries of a witness in $\Z[x_1,\ldots,x_n]$.
For the subrings of $\Z^{\mathrm{tr}}$, we can take one polynomial of total degree at most four.
\end{Theorem}

The polynomial may depend on $S$ but is independent of $R$.
To see the assertion on the witnesses, take $R=\Z[x_1,\ldots,x_n]$ in \textup{(iii)}.
In particular, integer inputs in $S$ have integer witnesses.

\subsection{Consequences}
By Hilbert's tenth problem over $R$, we mean the following problem.
Given a polynomial with integer coefficients, decide whether it has a zero in $R$.
The number of variables may vary.
A problem is \emph{undecidable} if no algorithm gives the correct answer and stops for every input.
The first-order theory of $R$ is the set of true sentences about $R$ in the language of rings.
We use $0,1,+,-,\cdot$ and equality in this language.
In the existential theory, we only consider sentences with existential quantifiers followed by a formula without quantifiers.

\begin{Corollary}\label{integerscor}
There is one integer polynomial which defines $\Z$ over every subring $R$ of $A$ as in \eqref{uniform}.
Hilbert's tenth problem, the existential theory and the first-order theory are undecidable over each such $R$.
For every subring of $\Z^{\mathrm{tr}}$, Hilbert's tenth problem is undecidable even for polynomials of total degree exactly four.
In both assertions on Hilbert's tenth problem, we may bound the number of variables by an absolute constant.
\end{Corollary}

We next consider complex conjugation.
Let $\Qab$ be the maximal abelian extension of $\Q$ in $\QB$.
Put
\[
 \Q^{\mathrm{rab}}=\Qab\cap\R,\qquad
 \Z^{\mathrm{ab}}=\O_{\Qab},\qquad
 \Z^{\mathrm{rab}}=\O_{\Q^{\mathrm{rab}}}.
\]

\begin{Corollary}\label{conjugationcor}
The following two sets have Diophantine definitions uniform in the subring $R$ of $A$.
\[
 \{(x,y)\in R^2:y=\overline x\},\qquad R\cap\Z^{\mathrm{tr}}.
\]
In particular, $\Z^{\mathrm{rab}}$ is Diophantine over $\Z^{\mathrm{ab}}$.
Both corollaries apply to every subring of $\O_L$ for every field $\Q\subseteq L\subseteq\Qab$.
\end{Corollary}

\begin{Example}\label{orderex}
The first set in Corollary~\ref{conjugationcor} need not be the graph of a map from $R$ to $R$.
Indeed, put $x=\sqrt2+i$ and $R=\Z[x]$.
We have $\overline x=(2x-x^3)/3$.
Thus $\Q(x)$ contains both $\sqrt2$ and $i$.
Hence $[\Q(x):\Q]=4$.
Since $x$ satisfies $x^4-2x^2+9=0$, the elements $1,x,x^2,x^3$ form a $\Z$-basis of $R$.
The expression for $\overline x$ gives $\overline x\notin R$.
\end{Example}

\subsection{Previous results and questions}\label{history}
We prove the corollaries in Section~\ref{consequences}.

\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item \emph{Totally real fields.}
Mazur, Rubin and Shlapentokh \cite[Remark~2.13]{MRSunits} attribute the following conjecture to Julia Robinson (see her remark in \cite{Rob}, quoted in \cite[p.~8]{Fuk}).
For every totally real algebraic extension $K$ of $\Q$, the first-order theory of $\O_K$ is undecidable.
Fukuzaki \cite[p.~7]{Fuk} suggested the same conjecture for every subring of $\Z^{\mathrm{tr}}$.
Corollary~\ref{integerscor} gives a Diophantine definition of $\Z$ over all these rings.
Koenigsmann \cite[Section~5.3]{Koe} listed Hilbert's tenth problem over $\Z^{\mathrm{tr}}$ among the open problems.

\item \emph{Complex conjugation.}
Koenigsmann \cite[Section~5.3]{Koe} asked whether $\Q^{\mathrm{rab}}$ is definable in $\Qab$.
He conjectured that $\Z^{\mathrm{rab}}$ is definable in $\Z^{\mathrm{ab}}$.
Corollary~\ref{conjugationcor} gives a Diophantine definition in the ring.
We do not settle the question about the two fields.
Springer \cite[Theorem~1.1]{SprA} gave an existential definition of $\Z^{\mathrm{tr}}$ in $A$.
He also proved that $\Z$ is first-order definable in $\Z^{\mathrm{ab}}$ in \cite[Theorem~1.1]{SprB}.

\item \emph{Abelian extensions.}
Koenigsmann \cite[Section~5.3]{Koe} also listed Hilbert's tenth problem over $\Z^{\mathrm{ab}}$ among the open problems.
Mazur, Rubin and Shlapentokh \cite[Theorem~1.1]{MRSab} proved first-order undecidability for the ring of integers of every abelian extension of $\Q$.
In \cite[Proposition~1.3(2)]{MRSab} they gave one first-order formula defining $\Z$ over all these rings without parameters.
Corollary~\ref{integerscor} gives existential undecidability.
In particular, it answers Question~3.1(b) of Kartas \cite{Kar} affirmatively.
For $p=7,11,13$, Mazur, Rubin and Shlapentokh \cite[Conjecture~1.9]{MRSst}, \cite[Conjecture~5.3]{MRSab} conjectured the existence of a field $L$ such that $\Qab/L$ is cyclic of degree $p$ and $\O_L$ is Diophantine undecidable.
Just after each statement they also conjectured that $\Z$ is existentially definable over $\O_L$ for such an $L$.
In both papers they explicitly stated that they did not make this conjecture for $\Z^{\mathrm{ab}}$.
We obtain both conclusions for every such $L$ and also for $L=\Qab$.
For a computable ring $R$, the formulation in \cite[Question~2.1]{MRSst} allows coefficients in $R$.
We prove undecidability over $\O_L$ even for a single polynomial equation with integer coefficients.
We check the existence of these fields in Section~\ref{consequences}.

\item \emph{The coefficients and the ring.}
Demeyer \cite[Section~6.2, Main Theorem~6.3]{Dem} considered polynomial rings in at least one variable over $\O_L$ for a recursive totally real algebraic extension $L$ of $\Q$.
He related the allowed coefficients to Galois invariance.
For example, take $L=\Qtr$ and take the field denoted by $F$ in \cite{Dem} to be $\Q$.
Indeed, we can decide membership in $\Qtr$ by Section~\ref{basic}.
The allowed coefficients are then polynomials over $\Z$.
For the ring of integers of a number field, see Pasten \cite[Proposition~4.13]{Pas}, where a finite set of ring generators is named.
For a fixed number field $K$ with a real embedding, Bhargava and Burungale \cite[Corollary~1.1(2)]{BB} gave a definition of $\Z$ of degree at most four uniform over the subrings of $K$.
Their Proposition~4.3 deduces this from the Diophantine definition of $\Z$ in $K$ in their Theorem~A.
Their rings may contain nonintegral elements.
In Theorem~\ref{main} the elements are integral, but their degrees over $\Q$ are unbounded.
We use only integer coefficients and no indeterminates in the base ring.
\end{enumerate}

\subsection{Idea of the proof}
The main step is to define $\Z$ by one system over all the subrings.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item We construct a set $T_R$ in each subring $R$ of $\Z^{\mathrm{tr}}$.
It contains the terms $1,7,48,\ldots$ of a recurrence and is contained in $\Z$.
We first explain why these two inclusions suffice to define $\Z$ in Section~\ref{basic}.
\item We use eleven points in the projective plane.
Their positions depend on an element $t$ of $R$.
If $t\notin\Z$, we can repeat a sequence of six quadratic transformations indefinitely.
The nonnegativity of a height then gives a lower bound.
If $t$ is a positive term of the recurrence, three specified points lie on a line after a prescribed number of repetitions.
We start on this line and go back to the original plane.
\item The lower bound involves an irrational coefficient.
We use two moving points to replace it by two inequalities with integer coefficients.
This gives $T_R$ in Section~\ref{twopoints}.
\item In Section~\ref{complex} we pass to subrings of $A$.
In Section~\ref{classification} we test polynomials of arbitrary degree by using their remainders of degree at most one.
One extra linear form makes the Galois action on all the entries simultaneous.
\end{enumerate}

\section{Preliminaries and reduction to an integer sequence}\label{basic}

\subsection{Equations and algorithms}
We first give the conventions and the facts used in the proof.
For $x,y$ in a ring $R$, we write $x\mid y$ in $R$ if $y=xw$ for some $w\in R$.
The condition that $x$ is a unit means that $xw=1$ for some $w\in R$.
Thus, in a finite system of equations, both conditions can be expressed by adding variables.
We always quantify the added variables over the ring in question.

\begin{Lemma}\label{combine}
Over every subring of $A$, a finite system of polynomial equations with integer coefficients is equivalent to one such equation.
Over the subrings of $\Z^{\mathrm{tr}}$, one equation of total degree at most four suffices if we allow additional variables.
\end{Lemma}
\begin{proof}
Every $x\in F$ has a unique expression $x=s+it$ with $s,t\in\Qtr$.
Thus $F\cap\R=\Qtr$.
Moreover, if $\sigma\in\Gal(\QB/\Q)$, then
\begin{equation}\label{commute}
 \sigma(\overline x)=\sigma(s)-\sigma(i)\sigma(t)
                  =\overline{\sigma(x)}.
\end{equation}
Here we used $\sigma(s),\sigma(t)\in\R$ and $\sigma(i)=\pm i$.
If $u^3=2$ in $F$, then $u\overline u=\sqrt[3]{4}$ belongs to $F\cap\R$.
This is impossible since $X^3-4$ is irreducible over $\Q$ and has two nonreal roots.
Therefore
\[
 f=g=0\quad\Llr\quad f^3-2g^3=0
\]
for $f,g\in F$.
Indeed, if $g\ne0$, the right-hand side gives $(f/g)^3=2$.
Repetition proves the first assertion.

For the second assertion, we compute each polynomial by additions and multiplications.
For each operation we add a variable for its value.
For example, we replace a product of two previously computed values $u,v$ by $w$ and add $w-uv=0$.
Thus we get equations $f_j=0$ of degree at most two.
Every solution extends to the new system by taking the actual values.
Conversely, the new equations force these values successively.
Since $R\subseteq\R$, we can replace the equations by $\sum_j f_j^2=0$.
This proves the assertion.
\end{proof}

\begin{Fact}[Lagrange's four-square theorem]\label{four}
Every nonnegative integer is a sum of four squares of integers.
\end{Fact}
For a positive integer $n$, Jacobi's formula gives
\[
 \#\left\{(z_1,z_2,z_3,z_4)\in\Z^4:\sum_{j=1}^4z_j^2=n\right\}
 =8\sum_{\substack{d\mid n\\ d>0,\ 4\nmid d}}d.
\]
See the proof by Hirschhorn \cite[p.~61, (1.1)]{Hir}.
The term $d=1$ gives at least eight representations.
For $n=0$ we take all four integers to be zero.

\begin{Fact}[Davis--Putnam--Robinson--Matiyasevich {\cite[Eq.~(2) and Basic Theorem]{Mat}}]
\label{dprm}
Let $k\ge1$ and let $E\subseteq\Z_{>0}^k$ be computably enumerable.
There is an integer polynomial $P$ in $k+m$ variables, for some $m\ge0$, such that, for every $\bm x\in\Z_{>0}^k$,
\[
 \bm x\in E\quad\Llr\quad
 P(\bm x,\bm y)=0\ \text{for some }\bm y\in\Z_{>0}^m.
\]
\end{Fact}
In \cite{Mat}, an enumerable predicate is described by an algorithm which stops precisely on the true inputs.
A list gives such an algorithm by waiting for the input to appear.
Conversely, at step $j$ we can run the first $j$ computations for $j$ steps each and list the inputs on which the computations have stopped.

We will apply Fact~\ref{dprm} to subsets of $\Z^k$.
For a computably enumerable set $E\subseteq\Z^k$, the set of pairs $\bm p,\bm q\in\Z_{>0}^k$ with $\bm p-\bm q\in E$ is computably enumerable.
Indeed, for each pair we wait for the difference to appear in the list of $E$.
We run these tests in parallel as above.
We apply Fact~\ref{dprm} to the pairs and add $x_j=p_j-q_j$ for $1\le j\le k$.
Every integer is a difference of two positive integers.
By Fact~\ref{four}, we have
\[
 u\in\Z_{>0}\quad\Llr\quad
 u=1+\sum_{j=1}^4w_j^2\quad\text{for some }w_1,\ldots,w_4\in\Z.
\]
We use this condition for each positive variable, including those in $\bm p,\bm q$.
Thus we obtain a finite system over $\Z$ for $E$.
Once we have a uniform definition of $\Z$ over $R$, we can use this system over $R$ by requiring all its variables to belong to $\Z$.

\begin{Fact}[Exact computations with algebraic numbers {\cite[Sections~5 and~6]{TY}}]
\label{effective}
We can represent real algebraic numbers by rational polynomials and isolating data for their real roots.
We can represent a complex algebraic number by its real and imaginary parts.
In this representation we can do field operations, test equality, take complex conjugates and list all roots of a nonzero polynomial in $\Q[X]$.
\end{Fact}
For example, we can specify a real root by a rational interval containing that root and no other real root of its polynomial.
We use the real root computations in Section~5 of \cite{TY} and the passage to complex roots in Section~6 there.

We record three consequences of Fact~\ref{effective}.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item We can enumerate $\QB$ by enumerating nonzero polynomials in $\Q[X]$ and listing their roots.
We can find the minimal polynomial of a given algebraic number by testing monic irreducible polynomials over $\Q$.
For completeness, irreducibility can be tested by a finite search.
Clear denominators and take the primitive part $f\in\Z[X]$ of degree $d$.
Take $d+1$ distinct integers $b_j$ with $f(b_j)\ne0$.
For any factor in $\Z[X]$, its values at these integers divide $f(b_j)$.
There are only finitely many choices.
Interpolation and division test all possible proper factors.
Gauss's lemma now gives the test over $\Q$.
\item We can check integrality by testing the coefficients of the monic minimal polynomial.
We can also check total reality by listing all its roots.
Since $x\in F$ if and only if $\Re x,\Im x\in\Qtr$, we can decide membership in $A$ and enumerate $A$.
\item We can list the conjugates of each entry of a tuple and test equality between values of any integer polynomial on such tuples.
\end{enumerate}

Recall that each embedding of a number field in $\QB$ extends to an element of $\Gal(\QB/\Q)$.
Thus we obtain all conjugates by applying these automorphisms.
We will use the following observation.
If an algebraic integer $\alpha$ satisfies $|\sigma(\alpha)|<1$ for every $\sigma\in\Gal(\QB/\Q)$, then $\alpha=0$.
Indeed, otherwise the product of its distinct conjugates is a nonzero integer of absolute value less than one.

\subsection{Which integers do we need?}
For $n\ge0$, define $U_n$ by
\begin{equation}\label{sequence}
 U_0=0,\qquad U_1=1,\qquad U_{n+2}=7U_{n+1}-U_n.
\end{equation}
Thus the first terms are $0,1,7,48,329$.
Since $U_{n+2}>6U_{n+1}$ if $U_{n+1}>U_n\ge0$, the sequence is strictly increasing and unbounded.
Modulo $2$, the pair $(0,1)$ returns after $(1,1)$ and $(1,0)$.
Hence there are arbitrarily large odd terms.

\begin{Proposition}\label{target}
There is a finite system of polynomial equations with integer coefficients in one input $t$ and a fixed number of additional variables with the following property.
For every subring $R$ of $\Z^{\mathrm{tr}}$, let $T_R$ be the set of $t\in R$ for which the system has a solution in $R$.
Then
\begin{equation}\label{sandwich}
 \{U_n:n\ge1\}\subseteq T_R\subseteq\Z.
\end{equation}
\end{Proposition}

We will prove Proposition~\ref{target} in Section~\ref{twopoints}.
We first explain why we need only the two inclusions in \eqref{sandwich}.
In particular, we need no information on the other integers in $T_R$.
Put
\begin{equation}\label{roots}
 \lambda=\frac{7+3\sqrt5}{2},\qquad
 \theta=\frac{3-\sqrt5}{2}.
\end{equation}
We have $\lambda^2-7\lambda+1=0$ and $\theta^2-3\theta+1=0$.
Thus $\lambda$ is a root of the characteristic polynomial of \eqref{sequence}.
We use it again in Sections~\ref{period} and~\ref{complex}.

\begin{Lemma}\label{extract}
Let $R$ be a subring of $\Z^{\mathrm{tr}}$ and let $T_R$ satisfy \eqref{sandwich}.
For $x\in R$, we have $x\in\Z$ if and only if there exist $d,f\in T_R$ and $w,z_1,\ldots,z_4\in R$ such that
\begin{equation}\label{extracteq}
 f=d(x+dw),\qquad d^2-4x^2-1=\sum_{j=1}^4 z_j^2.
\end{equation}
\end{Lemma}
\begin{proof}
First, suppose that \eqref{extracteq} holds.
Since $d,f\in\Z$ and $d^2\ge1$, we have
\[
 x+dw=f/d\in\Q\cap R=\Z.
\]
All the $z_j$ are totally real.
Hence $|\sigma(x)|<|d|/2$ for every $\sigma\in\Gal(\QB/\Q)$.
Thus for any two such automorphisms $\sigma,\tau$,
\[
 |\sigma(w)-\tau(w)|
 =\frac{|\sigma(x)-\tau(x)|}{|d|}<1.
\]
The same bound holds for every conjugate of the difference, by replacing $\sigma,\tau$ by $\rho\sigma,\rho\tau$.
Since $\sigma(w)-\tau(w)$ is integral, the observation preceding \eqref{sequence} gives $\sigma(w)=\tau(w)$.
Thus $w\in\Q\cap R=\Z$.
Hence $x\in\Z$.

Conversely, fix $x\in\Z$.
We will find $d,f$ with $f\equiv dx\bmod d^2$.
Take an odd $d=U_n>2|x|$ with $n\ge1$.
Choose a positive odd integer $m\equiv x\bmod d$.
Indeed, adding $d$ changes parity, and we can then add multiples of $2d$.

By induction using \eqref{sequence} and $\lambda^2=7\lambda-1$, we have
\[
 \lambda^j=-U_{j-1}+U_j\lambda\qquad(j\ge1).
\]
Write $s=-U_{n-1}$.
The conjugate of $\lambda$ is $\lambda^{-1}=7-\lambda$.
Taking norms in $\lambda^n=s+d\lambda$, we obtain
\[
 1=s^2+7sd+d^2,\qquad s^2\equiv1\pmod d.
\]
Therefore, modulo $d^2\Z[\lambda]$, we have
\begin{align*}
 -U_{mn-1}+U_{mn}\lambda
 &=(s+d\lambda)^m\\
 &\equiv s^m+mds^{m-1}\lambda
       &&\text{by the binomial theorem}\\
 &\equiv s^m+md\lambda
       &&\text{since $m-1$ is even}.
\end{align*}
Since $1,\lambda$ form a $\Z$-basis of $\Z[\lambda]$, we get $U_{mn}\equiv md\equiv xd\bmod d^2$.
Take $f=U_{mn}$ and $w=(f-dx)/d^2$.
Then $d,f\in T_R$ by \eqref{sandwich} and $w\in\Z$.
Finally, $d^2-4x^2-1\ge0$.
Fact~\ref{four} gives the $z_j$ in $\Z$.
\end{proof}

\section{One quadratic transformation}\label{onestep}

We now start the proof of Proposition~\ref{target}.
We will use the same operation on two lists of eleven numbers.
One list specifies the positions of points.
The other list consists of linear combinations of heights.
The operation on the first list is exact.
For the second list we have to estimate the errors.

\subsection{Heights and coordinates}
For a nonzero vector $x=(x_0,\ldots,x_m)$ over $\QB$, let $[x]$ be its class up to multiplication by a nonzero scalar.
The set of these classes is the projective space $\Pr^m(\QB)$.
We write $[x]=[x_0:\cdots:x_m]$.
We often write $x$ for $[x]$ and $\Pr^2$ for $\Pr^2(\QB)$.
A line in $\Pr^2$ is given by a nonzero vector $\ell$ of three coefficients, also up to a nonzero scalar.
We use columns for both points and lines.
The line contains $X$ if and only if $\ell\cdot X=\ell^{\mathsf T}X=0$.
The cross product of two independent columns is nonzero and is orthogonal to both for this product.
Thus it gives the line through two distinct points or the intersection of two distinct lines.
We call a point or a line rational if it has a representative over $\Q$.

Let $L$ be a number field containing the coordinates of $x$.
Let $M_L$ be the set of places of $L$.
For each $v\in M_L$, let $L_v$ and $\Q_v$ be the completions of $L$ and $\Q$ at $v$ and its restriction, respectively.
We use the following absolute values $|\cdot|_v$ and local degrees $n_v=[L_v:\Q_v]$.
We set $|0|_v=0$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item An infinite place is an embedding $\sigma:L\hookrightarrow\C$ up to complex conjugation.
Put $|a|_v=|\sigma(a)|$.
Then $\Q_v=\R$.
We have $n_v=1$ for a real embedding and $n_v=2$ for a nonreal pair.
\item A finite place is a nonzero prime ideal $\mathfrak p$ of $\O_L$.
Let $p$ be the rational prime below $\mathfrak p$.
Write $e_v,f_v$ for the ramification index and the residue degree.
For $a\in L^\times$, let $\ord_{\mathfrak p}(a)$ be the exponent of $\mathfrak p$ in the fractional ideal $a\O_L$.
Put
\[
 |a|_v=p^{-\ord_{\mathfrak p}(a)/e_v},\qquad n_v=e_v f_v.
\]
Thus $|p|_v=p^{-1}$ and $\Q_v=\Q_p$.
\end{enumerate}
We use the absolute logarithmic Weil height
\[
 h(x)=\sum_{v\in M_L}\frac{n_v}{[L:\Q]}\log\max_{0\le j\le m}|x_j|_v,
 \qquad h_2(x)=\frac{h(x)}{\log 2}.
\]
At all but finitely many finite places every nonzero coordinate has absolute value one.
For a number $u$ put $h_2(u)=h_2([1:u])$.

We check the two choices in this definition.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Multiplying $x$ by $a\in L^\times$ adds zero to $h(x)$.
Indeed, by the formula for the norm of a principal ideal,
\[
 \sum_{v\ {\rm finite}}n_v\log|a|_v
 =-\sum_{v\ {\rm finite}} f_v\ord_{\mathfrak p}(a)\log p
 =-\log|N_{L/\Q}(a)|.
\]
Here $\mathfrak p$ and $p$ correspond to $v$ as above.
The sum at infinity is $\log|N_{L/\Q}(a)|$ by the product over embeddings.
\item For an extension $L'/L$ of number fields and a place $w$ above $v$, $|\cdot|_w$ restricts to $|\cdot|_v$.
Moreover, $\sum_{w\mid v}n_w=[L':L]n_v$.
At infinity we count extensions of embeddings.
At finite places we use multiplicativity of ramification indices and residue degrees and the degree formula $\sum_{w\mid v}e(w/v)f(w/v)=[L':L]$ for the relative indices and degrees.
Thus $h(x)$ is unchanged on passing to $L'$.
Taking a common extension gives independence of $L$.
\end{enumerate}
Scaling one nonzero coordinate to $1$ now gives $h_2(x)\ge0$.
We divide by $\log 2$ so that a factor of $2$ at all infinite places contributes $1$.
Indeed, $\sum_{v\mid\infty}n_v=[L:\Q]$.

\smallskip
\noindent\textit{Three height estimates.}\par\nopagebreak[4]
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,beginpenalty=10000]
\item If $x\otimes y$ denotes the vector of all products $x_jy_k$, then
\begin{equation}\label{product}
 h_2(x\otimes y)=h_2(x)+h_2(y).
\end{equation}
Indeed, at each place the maximum of the products of the absolute values is the product of the two maxima.
Deleting repeated entries or zero entries, or changing signs, does not change the height.
\item Suppose that each entry of a nonzero vector $y$ is a sum of at most $b$ signed entries of $x$.
Then $h_2(y)\le h_2(x)+\log_2 b$.
Indeed, the triangle inequality gives a factor $b$ at infinity.
At finite places the ultrametric inequality gives a factor $1$.
More generally, if the entries are homogeneous integer polynomials of degree $d$ in $x$, and each has sum of absolute coefficients at most $b$, the same argument gives $h_2(y)\le d h_2(x)+\log_2 b$.
\item Suppose that $N$ is a matrix whose entries are integer polynomials in $s_1,\ldots,s_{11}$ of degree at most $d$.
Suppose that in each row the sum of the absolute values of all coefficients is at most $b$.
If $Nx\ne0$, then
\begin{equation}\label{matrixheight}
 h_2(Nx)\le h_2(x)+dJ+\log_2 b,\qquad
 J=h_2([1:s_1:\cdots:s_{11}]).
\end{equation}
Indeed, at each place one can bound each monomial in the $s_j$ by $\max(1,|s_1|_v,\ldots,|s_{11}|_v)^d$ and then use the argument in \textup{(ii)}.
\end{enumerate}

\subsection{The points and the lines}
For $s\in\QB$, put $p(s)=[1:s:s^3]$.
For distinct $a,b,c$, the points $p(a),p(b),p(c)$ are collinear if and only if $a+b+c=0$.
Indeed, a line cuts out an equation $u+vs+ws^3=0$.
For three different roots, $w\ne0$ and their sum is zero.
Conversely, if $a+b+c=0$, the coefficient of $s^2$ in $(s-a)(s-b)(s-c)$ is zero.

For $\bm s=(s_1,\ldots,s_{11})\in\QB^{11}$, our data consist of a point $X\in\Pr^2$ and eleven lines $\ell_i$ over $\QB$ satisfying
\begin{equation}\label{incidence}
 \ell_i\cdot X=\ell_i\cdot p(s_i)=0\qquad(1\le i\le11).
\end{equation}
We include the line $\ell_i$ in the data even if $X=p(s_i)$.
Indeed, in this case we need $\ell_i$ to determine the new data.
Put
\begin{equation}\label{rdef}
 H=h_2(X),\qquad r_i=h_2(\ell_i)-\frac23 H\qquad(1\le i\le11).
\end{equation}

Write $\bm r=(r_1,\ldots,r_{11})$.
Let $I\subseteq\{1,\ldots,11\}$ have three elements.
For any list $\bm z=(z_1,\ldots,z_{11})$ of complex numbers put
\[
 T_I(\bm z)=\sum_{i\in I}z_i,\qquad
 (L_I\bm z)_i=z_i+\left(\frac13-\bm 1_{i\in I}\right)T_I(\bm z),
\]
where $\bm 1_{i\in I}$ is $1$ if $i\in I$ and $0$ otherwise.
Thus each entry increases by $T_I(\bm z)/3$, and we also subtract $T_I(\bm z)$ at the three indices in $I$.
The sum on $I$ changes sign.
Thus $L_I^2$ is the identity.

\begin{Lemma}\label{step}
Put $\bm s'=L_I\bm s$.
Suppose that the entries of $\bm s$ are pairwise distinct, that the same holds for $\bm s'$, and that $T_I(\bm s)\ne0$.
Then there is a bijection from the data in \eqref{incidence} for $\bm s$ to those for $\bm s'$.
Both directions preserve rationality when the $s_i$ are rational.
For corresponding data, use primes for the new values in \eqref{matrixheight} and \eqref{rdef}.
Then
\begin{align}
 J'&\le J+3,\label{stepJ}\\
 |H'-H-T_I(\bm r)|&\le28(J+4),\label{stepH}\\
 |r'_i-(L_I\bm r)_i|&\le27(J+4)\qquad(1\le i\le11).
 \label{stepR}
\end{align}
\end{Lemma}

\begin{proof}
We may take $I=\{1,2,3\}$ by changing the indices.
Put $a=s_1$, $b=s_2$, $c=s_3$ and $S=a+b+c$.
For example, $3s'_1=a-2b-2c$ and $3s'_4=3s_4+a+b+c$.
Thus every entry of $[3:3s'_1:\cdots:3s'_{11}]$ is a sum of at most six signed entries of $[1:s_1:\cdots:s_{11}]$.
This proves \eqref{stepJ} since $\log_2 6<3$.

\medskip
\noindent\textit{Step 1. We change the three centers to the coordinate points.}
Use the column $(1,s,s^3)^{\mathsf T}$ for $p(s)$ and put
\[
 N=\big((b-c)p(a),\ (c-a)p(b),\ (a-b)p(c)\big).
\]
Let $D$ be the matrix with first row $(bc(b+c),-(b^2+bc+c^2),1)$ and the other two rows obtained by cyclically permuting $a,b,c$.
The first entry of $Dp(s)$ is
\[
 s^3-(b^2+bc+c^2)s+bc(b+c)=(s-b)(s-c)(s+b+c).
\]
Thus $DN$ is the scalar matrix with diagonal entry $(b-c)(a-b)(a-c)S\ne0$.
In particular, $D$ represents the inverse of $N$ in projective coordinates.
We use $x=DX$ and $m_i=N^{\mathsf T}\ell_i$.
Then $m_i\cdot x=\ell_i\cdot NDX$, a nonzero scalar times $\ell_i\cdot X$.
The same calculation applies to $p(s_i)$ in place of $X$.
Thus the incidences are preserved.
The three centers $p(a),p(b),p(c)$ become the coordinate points $e_1,e_2,e_3$, represented by the three standard basis vectors.

Use $N',D'$ for the same matrices with parameters $a-2S/3,b-2S/3,c-2S/3$.
For $s=s_i$ with $i>3$, the first entry of $D'p(s+S/3)$ is
\[
 (s-b+S)(s-c+S)(s-a).
\]
Since $s-b+S=s+c+a$ and $s-c+S=s+a+b$, the product of the first entries of $Dp(s)$ and $D'p(s+S/3)$ is
\[
 (s-a)(s-b)(s-c)(s+a+b)(s+b+c)(s+c+a).
\]
This expression is symmetric in $a,b,c$.
Thus we get the same product for the second and third entries.
The first three factors are nonzero by the distinctness before the change.
For example, $s+b+c=0$ would give $s+S/3=a-2S/3$.
Thus the last three factors are nonzero by the distinctness after the change.
For each of the last eight points, write $P=Dp(s)=[p_1:p_2:p_3]$ and $P^*=D'p(s+S/3)$.
Thus the coordinates of $P^*$ are proportional to the reciprocals of those of $P$.
Multiplying by $p_1p_2p_3$, we get
\begin{equation}\label{quad}
 P\longmapsto P^*=[p_2p_3:p_3p_1:p_1p_2].
\end{equation}

\medskip
\noindent\textit{Step 2. We determine the new moving point $y$ and the first three lines.}
For $i=1,2,3$, the $i$-th entry of $m_i$ is zero.
We interchange its two other entries to get $m'_i$.
If $x$ is not a coordinate point, put $y=[x_2x_3:x_3x_1:x_1x_2]$.
Indeed, the three old lines have representatives
\[
 (0,x_3,-x_2),\qquad (x_3,0,-x_1),\qquad (x_2,-x_1,0).
\]
After the interchanges all three lines contain $y$.
If $x=e_1$ and $m_1=[0:u:v]$, put $y=[0:u:-v]$.
Then $m'_1=[0:v:u]$ contains $y$ and the other two new lines are the line through $e_2,e_3$.
The same rule with permuted indices applies at $e_2,e_3$.
In all cases the three new lines determine $y$ uniquely.
Indeed, one line cannot contain all three coordinate points.
Interchanging twice recovers the original lines and hence $x$.
For example, if $x_1=0$ and $x_2x_3\ne0$, we get $y=e_1$.
The line $m'_1=[0:-x_2:x_3]$ then recovers $x=[0:x_2:x_3]$.

We have
\begin{equation}\label{threeheights}
 h_2(y)+h_2(x)=\sum_{i=1}^3 h_2(m_i),\qquad
 h_2(m'_i)=h_2(m_i)\quad(1\le i\le3).
\end{equation}
For the first equality, suppose first that $x$ is not a coordinate point.
Up to signs, zeros and repetitions, the entries of $m_1\otimes m_2\otimes m_3$ and $x\otimes y$ are the same.
They are $x_j^2x_k$ for $j\ne k$ and $x_1x_2x_3$.
Hence \eqref{product} gives the equality.
At $e_1$ the equality reduces to $h_2(y)=h_2(m_1)$.
This follows from the displayed coordinates at $e_1$.
Permuting the indices proves the other two cases.

\medskip
\noindent\textit{Step 3. We determine each of the other eight lines.}
Write $P=Dp(s_i)=[p_1:p_2:p_3]$ and $m_i=[u_1:u_2:u_3]$ for a fixed $i>3$.
All entries of $P$ are nonzero.
If $x$ is not a coordinate point, put
\[
 m'_i=[u'_1:u'_2:u'_3],\qquad u'_j=p_jx_ju_j\quad(1\le j\le3).
\]
At most one $x_j$ is zero.
At least two $u_j$ are nonzero since $\sum_{j=1}^3p_ju_j=0$.
Thus $m'_i$ is defined.
Its products with $y$ and $P^*$ are zero.
Indeed, the two products are
\[
 (x_1x_2x_3)\sum_{j=1}^3p_ju_j,\qquad
 (p_1p_2p_3)\sum_{j=1}^3x_ju_j,
\]
respectively.
If $x$ is a coordinate point, let $m'_i$ be the line through $y$ and $P^*$.
They are distinct since $y$ has a zero entry.

These rules are reversible.
Indeed, $y=P^*$ holds exactly when $x=P$, by \eqref{quad} and Step~2.
In this case the diagonal multipliers $p_jx_j$ are all nonzero.
The reverse multipliers $(P^*)_jy_j$ undo them up to a common scalar.
Otherwise both lines are unique.

We next prove
\begin{equation}\label{otherlines}
 \left|h_2(m'_i)-h_2(m_i)-h_2(y)+h_2(x)\right|\le 2h_2(P)+1.
\end{equation}
Suppose first that $x$ is not a coordinate point.
Take distinct $j,k,l$ in $\{1,2,3\}$.
Use the representatives $y_j=x_kx_l$ and $u'_j=p_jx_ju_j$.
Then
\begin{align*}
 x_ku'_j&=p_jx_jx_ku_j=p_jy_lu_j,\\
 x_ju'_j&=p_jx_j(x_ju_j)\\
        &=-p_jx_j(x_ku_k+x_lu_l) &&\text{since $m_i\cdot x=0$}\\
        &=-p_j(y_lu_k+y_ku_l).
\end{align*}
Thus each entry of $x\otimes m'_i$ is a sum of at most two signed entries of $P\otimes y\otimes m_i$.
By \eqref{product} we get
\[
 h_2(x)+h_2(m'_i)\le h_2(P)+h_2(y)+h_2(m_i)+1.
\]
If $x$ is a coordinate point, then $h_2(x)=0$.
The cross product of $y$ and $P^*$ gives $h_2(m'_i)\le h_2(y)+h_2(P^*)+1$.
In the reverse direction the same bounds use $h_2(P^*)$ if $y$ is not a coordinate point and $h_2(P)$ otherwise.
Since $h_2(P^*)\le2h_2(P)$ by \eqref{quad}, we get \eqref{otherlines}.

\medskip
\noindent\textit{Step 4. We return to the original coordinates.}
Put $X'=N'y$ and $\ell'_i=(D')^{\mathsf T}m'_i$ for $1\le i\le11$.
The preceding steps prove the bijection and the assertion on rationality.

Write $\widetilde H,\widetilde r_i$ for the quantities in \eqref{rdef} computed with $x,m_i$.
Use primes for those computed with $y,m'_i$.
By \eqref{threeheights},
\[
 \widetilde H'-\widetilde H
 =\sum_{i=1}^3 h_2(m_i)-2\widetilde H=T_I(\widetilde{\bm r}).
\]
For $i\in I$, the line height is unchanged.
Hence we subtract $2T_I(\widetilde{\bm r})/3$ from $\widetilde r_i$.
For $i\notin I$, put $\delta_i=h_2(m'_i)-h_2(m_i)-(\widetilde H'-\widetilde H)$.
Then
\[
 \widetilde r'_i-\widetilde r_i
 =\tfrac13(\widetilde H'-\widetilde H)+\delta_i
 =\tfrac13 T_I(\widetilde{\bm r})+\delta_i,\qquad
 |\delta_i|\le2h_2(Dp(s_i))+1
\]
by \eqref{otherlines}.
Thus the main terms in both cases give $L_I$.

Put $E=J+4$.
The factored formula for $Dp(s_i)$ in Step~1 has degree three and sum of absolute coefficients at most $2\cdot2\cdot3$ in each entry.
Thus $h_2(Dp(s_i))\le3J+4$ and $2h_2(Dp(s_i))+1\le6E$.
For $N,D$ and their transposes, we can take $d=4$ and $b=9$ in \eqref{matrixheight}, by their displayed entries.
This holds also for the primed matrices with $J'$ in place of $J$.
Since $J'\le J+3$, a change in either direction changes a point or line height by at most $4(J+3)+\log_2 9<4E$.
Thus
\[
 |H-\widetilde H|\le4E,\qquad
 |r_i-\widetilde r_i|\le(1+2/3)4E=20E/3,
\]
and the same bounds hold with primes.
For \eqref{stepH} the total error is at most $8E+3(20E/3)=28E$.
For \eqref{stepR}, each row of $L_I$ has sum of absolute entries at most $2$.
Thus the total error is at most $(1+2)20E/3+6E=26E\le27E$.
\end{proof}

\section{Six transformations and a lower bound}\label{period}

\subsection{The calculation for a list}
We use the following four triples of indices.
\[
 I=\{1,2,3\},\qquad G=\{4,10,11\},\qquad
 D=\{7,8,9\},\qquad C=\{4,5,6\}.
\]
We call the six successive operations with triples
\begin{equation}\label{order}
 I,\quad G,\quad D,\quad C,\quad D,\quad G
\end{equation}
one period.
Here $D$ denotes an index set.
The matrix $D$ in the proof of Lemma~\ref{step} will no longer be used.
The triples $G,D,C$ cover the indices outside $I$.
Only $4$ occurs in two of them.
For a list $\bm z$ we therefore put
\[
 a(\bm z)=z_1+z_2+z_3,\qquad b(\bm z)=2z_4+\sum_{i=5}^{11}z_i,\qquad
 v(\bm z)=\binom{a(\bm z)}{b(\bm z)}.
\]
Thus $a=T_I$ and $b=T_G+T_D+T_C$.
Let $\bm z'$ be the result of one period applied to $\bm z$.
We claim that
\begin{equation}\label{periodmatrix}
 v(\bm z')=Wv(\bm z),\qquad W=\begin{pmatrix}8&3\\-3&-1\end{pmatrix}.
\end{equation}

Write $a=a(\bm z)$ and $b=b(\bm z)$.
Just after $L_I$, denote the sums on $G,D,C$ by $g,h,c$, respectively.
Put $B=g+h+c=b+3a$.
Indeed, each entry outside $I$ increases by $a/3$ and the sum of the weights in $b$ is $9$.
For triples $K,K'$, the definition gives
\[
 T_{K'}(L_K\bm z)=T_{K'}(\bm z)+(1-\#(K\cap K'))T_K(\bm z).
\]
Thus we get the following table.
We use $G\cap C=\{4\}$ and $D\cap(G\cup C)=\emptyset$.
\[
\begin{array}{c|rrr}
 \text{last operation}& T_G&T_D&T_C\\ \hline
 I&g&h&c\\
 G&-g&g+h&c\\
 D&h&-g-h&B\\
 C&h&c&-B\\
 D&h+c&-c&-B+c
\end{array}
\]
Hence the six sums just before their respective operations are
\begin{equation}\label{sixsums}
 a,\quad g,\quad g+h,\quad B,\quad c,\quad h+c.
\end{equation}
Their sum is $a+3B$.
We add $a/3+B$ to each entry of $\bm z$.
We must also subtract the corresponding sum at the three indices of each triple.
The total for $G$ is $g+(h+c)=B$.
The total for $D$ is $(g+h)+c=B$.
The only sum for $C$ is $B$.
Consequently,
\begin{equation}\label{listchange}
 z'_i=z_i+a/3+B-
 \begin{cases}
 a&i\in I,\\
 2B&i=4,\\
 B&5\le i\le11.
 \end{cases}
\end{equation}
In $b$ the weight of index $4$ is $2$.
Hence the subtraction contributes $2\cdot 2B+7B=11B$ to the amount removed from $b$.
It follows that
\begin{align*}
 a(\bm z')&=a+3(a/3+B)-3a=-a+3B=8a+3b,\\
 b(\bm z')&=b+9(a/3+B)-11B=b+3a-2B=-3a-b.
\end{align*}
This proves \eqref{periodmatrix}.

\subsection{The choice of the eleven points}
For $t\in\Z^{\mathrm{tr}}$ take the initial list
\begin{equation}\label{initial}
 \bm s=(1,1,1,-2,1,1,1,1,1,1,1)+9t\bm u,\quad
 \bm u=(10,-11,1,0,20,-20,30,40,-70,50,-50).
\end{equation}
The four sums on $\bm u$ are zero.
Thus the coefficient of $t$ will never change.
We chose the constant terms so that the sum on $\{1,2,4\}$ after $j$ periods will be $9(U_j-t)$.
This will give the line we need when $t=U_j$.

\begin{Lemma}\label{positions}
If $t\notin\Z$, we can apply Lemma~\ref{step} indefinitely in the order \eqref{order}.
If $t=U_n$ with $n\ge1$, we can apply it for $n$ periods.
At the end of these periods exactly the points with indices $1,2,4$ lie on the line through the first two points.
\end{Lemma}
\begin{proof}
Each operation fixes $\bm u$.
We calculate the part independent of $t$.
After $j$ periods, starting with $j=0$, it has the form
\[
 (p_j,p_j,p_j,-p_j-q_j,q_j,q_j,q_j,q_j,q_j,q_j,q_j).
\]
Indeed, we start with $(p_0,q_0)=(1,1)$.
Write $p=p_j$, $q=q_j$.
Then $a=3p$, $b=-2p+5q$ and $B=7p+5q$.
Just after $L_I$, each entry outside $I$ has increased by $p$.
Thus $g=c=2p+q$ and $h=3p+3q$.
Formula \eqref{sixsums} gives
\[
 3p,\quad 2p+q,\quad 5p+4q,\quad 7p+5q,\quad 2p+q,\quad 5p+4q.
\]
By \eqref{listchange}, the new entries on $I$, at $4$ and at $5,\ldots,11$ are respectively
\[
 p+p+B-3p=6p+5q,\quad -p-q+p-B=-7p-6q,\quad q+p+B-B=p+q.
\]
Thus we get the required form again with
\[
 \binom{p_{j+1}}{q_{j+1}}
 =\begin{pmatrix}6&5\\1&1\end{pmatrix}\binom{p_j}{q_j}.
\]
In particular, $p,q>0$ and all six sums are positive.
The matrix has trace $7$ and determinant $1$.
Hence its square equals seven times the matrix minus the identity.
Thus $p_j-q_j$ satisfies the recurrence in \eqref{sequence} with initial values $0,9$.
We obtain
\begin{equation}\label{difference}
 p_j-q_j=9U_j,\qquad 5p_j+4q_j=9U_{j+1}.
\end{equation}

It remains to check distinctness before and after every operation.
If $t\notin\Z$, then $t\notin\Q$ by integrality.
The entries of $\bm u$ are different and the constant parts are rational.
Thus no two entries coincide.

Suppose that $t=U_n$ and $0\le j<n$.
At the start of the period the constant parts differ by at most $2p+q$ since $p\ge q$ by \eqref{difference}.
At any stage of this period the common additions cancel in each difference.
Each index occurs at most three times.
Each subtraction is in $[0,7p+5q]$.
Thus the amounts subtracted at any two indices both lie in $[0,3(7p+5q)]$.
Their difference has absolute value at most $3(7p+5q)$.
Hence any two constant parts differ by at most
\[
 2p+q+3(7p+5q)=23p+16q<6(5p+4q)=54U_{j+1}.
\]
Except for the pair $3,4$, the entries of $\bm u$ differ by at least $9$.
Thus the contribution from $9t\bm u$ has absolute value at least $81U_n>54U_{j+1}$.
For the pair $3,4$, the difference $s_3-s_4$ is least just after $L_I$.
Indeed, this operation subtracts $3p$ from the difference.
The later operations can only increase it.
Its least value is
\[
 2p+q+9t-3p=9(t-U_j)>0.
\]
These estimates include the end of the period.
After $n$ periods the sum on $\{1,2,4\}$ is $p_n-q_n+9t(10-11+0)=0$.
The collinearity criterion before \eqref{incidence} proves the assertion.
A fourth point on the line is impossible since the equation has degree at most three.
\end{proof}

\subsection{The lower bound}
We return to the data in \eqref{incidence}.
At the end of $j$ periods, use a subscript $j$ for the quantities $J,H$ and for $a=a(\bm r)$, $b=b(\bm r)$, $v=v(\bm r)$.
In the estimates below, $O(B)$ denotes a quantity of absolute value at most a constant times $B$, entry by entry for a vector.
The constant is absolute unless a subscript specifies its dependence.

By \eqref{stepJ} and \eqref{initial} we have
\begin{equation}\label{Jbound}
 J_0\le h_2(t)+10,\qquad J_{j+1}\le J_j+18.
\end{equation}
Indeed, the largest sum of absolute coefficients in \eqref{initial} is at most $2+9\cdot70<2^{10}$.
By \eqref{stepH}, \eqref{stepR}, \eqref{periodmatrix} and \eqref{sixsums},
\begin{align}
 v_{j+1}&=Wv_j+O(J_j+1),\label{vperiod}\\
 H_{j+1}&=H_j+10a_j+3b_j+O(J_j+1).\label{Hperiod}
\end{align}
Indeed, with no errors, \eqref{periodmatrix} gives $Wv_j$.
The sum in \eqref{sixsums} gives the increase of $H$, namely $a_j+3(b_j+3a_j)=10a_j+3b_j$.
At each step with triple $K$ we apply the fixed linear map
\[
 (H,\bm r)\longmapsto (H+T_K(\bm r),L_K\bm r)
\]
and add the errors in \eqref{stepH} and \eqref{stepR}.
Before any of the six steps, $J\le J_j+5\cdot3$.
Thus each error is $O(J_j+1)$.
At most five fixed linear maps act on it afterwards.
This proves the estimates with absolute constants.

Put $\Phi_j=a_j+\theta b_j$, with $\theta$ as in \eqref{roots}.
We have $(1,\theta)W=(8-3\theta,3-\theta)=\lambda(1,\theta)$.
Thus each period multiplies $\Phi_j$ by $\lambda>1$ up to an error which grows at most linearly in $j$.
If $\Phi_0$ is too negative, we will get $H_j<0$ for some $j$.

\begin{Lemma}\label{lower}
Let $t\in\Z^{\mathrm{tr}}\setminus\Z$.
For any data in \eqref{incidence} with \eqref{initial}, we have
\[
 \Phi_0\ge-19200(1+h_2(t)).
\]
\end{Lemma}
\begin{proof}
We first show that
\begin{equation}\label{phierror}
 |\Phi_{j+1}-\lambda\Phi_j|\le 2592(J_j+19).
\end{equation}
The final row of coefficients on $\bm r$ is $w=(1,1,1,2\theta,\theta,\ldots,\theta)$.
An error column $\bm e$ at the last step contributes $w\bm e$.
An error at the preceding step contributes $wL_G\bm e$ since the last triple is $G$.
We therefore calculate the rows in reverse order.
For a triple $K$, right multiplication by $L_K$ adds $d-\sum_{i\in K}w_i$ to each entry in $K$ and leaves the others unchanged, where $d=(\sum_{i=1}^{11}w_i)/3$.
The following table gives the row sums divided by three and the additions before we replace $w$ by $wL_K$.
\[
\begin{array}{c|rrrrrr}
 K&G&D&C&D&G&I\\ \hline
 d&1+3\theta&2+2\theta&4+\theta&7-\theta&8-2\theta&10-3\theta\\
 d-\sum_{i\in K}w_i&1-\theta&2-\theta&3-2\theta&1-\theta&2-\theta&7-3\theta
\end{array}
\]
For instance, the first sum on $G$ is $4\theta$.
The first addition is $1-\theta$.
It increases $d$ by $1-\theta$.
All entries stay positive.
The six row sums therefore have total $3(1+2+4+7+8+10)=96$.
Each individual error in \eqref{stepR} has absolute value at most $27(J_j+19)$.
This gives \eqref{phierror} since $96\cdot27=2592$.

By Lemma~\ref{positions}, all periods are defined.
Put $\Psi_j=\Phi_j+640(J_j+20)$.
Since $\lambda>6$, \eqref{Jbound} and \eqref{phierror} give
\begin{align*}
 \Psi_{j+1}-\lambda\Psi_j
 &\le2592(J_j+19)+640(J_j+38)-3840(J_j+20)\\
 &=-608J_j-3232<0.
\end{align*}
Suppose that $\Psi_0<0$.
Then $\Phi_j\le\Psi_j\le\lambda^j\Psi_0$.
By the second row of \eqref{vperiod} we have
\begin{align*}
 b_{j+1}
 &=-3a_j-b_j+O_t(j+1) &&\text{by \eqref{Jbound}}\\
 &=\theta^2 b_j-3\Phi_j+O_t(j+1) &&\text{since $3\theta-1=\theta^2$}.
\end{align*}
Since $-\Phi_j\ge(-\Psi_0)\lambda^j$, the quantity $-\Phi_j$ eventually exceeds any fixed multiple of $j+1$.
Thus $b_{j+1}\ge\theta^2 b_j+1$ for all sufficiently large $j$.
From any such index $j_0$ we get $b_{j_0+k}\ge\theta^{2k}b_{j_0}+1$ for $k\ge1$ by iteration.
Since $0<\theta<1$, we have $b_j>0$ eventually.
Now \eqref{Hperiod} gives
\[
 H_{j+1}-H_j=10\Phi_j+(3-10\theta)b_j+O_t(j+1)\le-1
\]
for all sufficiently large $j$, since $3-10\theta<0$.
This contradicts $H_j\ge0$.
Therefore $\Psi_0\ge0$.
By \eqref{Jbound}, $\Phi_0\ge-640(h_2(t)+30)\ge-19200(1+h_2(t))$.
\end{proof}

\section{Two moving points and the equations}\label{twopoints}

\subsection{Two linear combinations}
For the same list \eqref{initial}, take two sets of data $(X,\ell_1,\ldots,\ell_{11})$ and $(Y,m_1,\ldots,m_{11})$ as in \eqref{incidence}.
Write $v_X,v_Y$ for their initial columns $v(\bm r)$, respectively.
Put
\begin{equation}\label{two}
 \binom{\xi}{\eta}=v_X+Mv_Y,\qquad
 M=\begin{pmatrix}1&1\\-1&-2\end{pmatrix}.
\end{equation}
We explain the choice of $M$.
It satisfies
\[
 (1,\theta)M=(1-\theta)(1,\theta),\quad
 M^2=\begin{pmatrix}0&-1\\1&3\end{pmatrix},\quad M^4=W^{-1}.
\]
Thus $M$ preserves the direction of the row used in Lemma~\ref{lower}.
It also lets us use the line in Lemma~\ref{positions} twice.

\begin{Lemma}\label{twosides}
For the two entries in \eqref{two} we have the following assertions.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item If $t\in\Z^{\mathrm{tr}}\setminus\Z$, then $\xi+\theta\eta\ge-(2-\theta)19200(1+h_2(t))$.
\item If $t=U_n$ with $n\ge1$, then for every real number $B>0$ there are rational data with $\xi<-B$ and $\eta<-B$.
\end{enumerate}
\end{Lemma}
\begin{proof}
By \eqref{two} we have
\[
 \xi+\theta\eta=(1,\theta)v_X+(1-\theta)(1,\theta)v_Y.
\]
Lemma~\ref{lower} applies to both columns.
Since $1-\theta>0$, this proves the first assertion.

For the second assertion, fix $n$.
We start at the end of $n$ periods.
All eleven points are rational.
Let $l$ be the line through the points with indices $1,2,4$ from Lemma~\ref{positions}.
Take a rational point $Z$ on $l$ different from these three points.
Put $h=h_2(Z)$.
For the three indices the line in \eqref{incidence} is $l$ and has height $O_n(1)$.
For each other index the line has height $h+O_n(1)$.
Indeed, taking the cross product with the fixed point is a rational linear map.
On the two-dimensional space representing $l$ it is injective since the fixed point does not lie on $l$.
It therefore has a rational linear left inverse on its image.
Clearing denominators and using the height bound for linear forms in both directions gives the assertion.

Thus $r_i=-2h/3+O_n(1)$ for $i=1,2,4$, and $r_i=h/3+O_n(1)$ otherwise.
In particular,
\[
 v_n=\binom{-2\cdot2/3+1/3}{-2\cdot2/3+7/3}h+O_n(1)
     =\binom{-1}{1}h+O_n(1).
\]
By Lemmas~\ref{positions} and~\ref{step} we can go back $n$ periods with rational data.
By \eqref{vperiod} and \eqref{Jbound},
\[
 v_j=W^{-1}v_{j+1}+O_n(1)\qquad(0\le j<n).
\]
The bounds for the errors are independent of $Z$ since all the lists of parameters are fixed by $n$.
Applying this formula $n$ times gives
\[
 v_0=\binom{\alpha}{\beta}h+O_n(1),\qquad
 \binom{\alpha}{\beta}=W^{-n}\binom{-1}{1}.
\]

We now choose the heights of the two terminal points.
We want the leading terms in \eqref{two} to be equal and negative.
Thus we look for positive integers $d,e$ such that
\[
 d\binom{\alpha}{\beta}+eM\binom{\alpha}{\beta}=\binom{-1}{-1}.
\]
Since $W^{-1}=M^4$, the two matrices commute.
Hence the coefficient matrix of this system is
\[
 \begin{pmatrix}\alpha&\alpha+\beta\\ \beta&-\alpha-2\beta\end{pmatrix}
 = W^{-n}\begin{pmatrix}-1&0\\1&-1\end{pmatrix}.
\]
Its determinant is $1$ since $\det W=1$.
Cramer's rule gives $d=2\alpha+3\beta$ and $e=\beta-\alpha$.
These are integers since $W^{-1}$ has integer entries.

To see positivity, we show $-\beta\le\alpha<0<\beta$ by induction.
This holds for $(-1,1)$.
The next pair is $(-\alpha-3\beta,3\alpha+8\beta)$ by $W^{-1}$.
Its first entry is at most $-2\beta$ and the sum of the entries is $2\alpha+5\beta\ge3\beta$.
Thus the inequalities hold again.
In particular, $d\ge\beta>0$ and $e>0$.

Let $P,Q$ be the columns representing the first two points after $n$ periods, each with first coordinate $1$.
They form a rational basis of the space representing $l$ and depend only on $n$.
For a positive integer $k$, use the terminal points $[P+2^{dk}Q]$ and $[P+2^{ek}Q]$.
For each family only finitely many $k$ give one of the three excluded points.
Their heights are $dk+O_n(1)$ and $ek+O_n(1)$, respectively.
Indeed, the map given by the columns $P,Q$ has a rational left inverse, and $h_2([1:2^{dk}])=dk$ and $h_2([1:2^{ek}])=ek$.
Going back with the first point for $X$ and the second for $Y$ now gives $\xi=-k+O_n(1)$ and $\eta=-k+O_n(1)$.
\end{proof}

\subsection{A system over every totally real subring}
Only the initial list \eqref{initial} occurs in the equations below.
Neither the number of periods nor the intermediate points are variables.

\begin{proof}[Proof of Proposition~\ref{target}]
Fix a subring $R$ of $\Z^{\mathrm{tr}}$ and $t\in R$.
Use the two sets of data in \eqref{two}.
For each point and line use a triple $z=(z_1,z_2,z_3)$ in $R^3$.
Impose the equations \eqref{incidence} for both sets of data.
For each triple separately add the equation
\begin{equation}\label{primitive}
 w_1z_1+w_2z_2+w_3z_3=1
\end{equation}
with three new variables in $R$.
This ensures that the triple is nonzero.
We do not require the parameters to be distinct in the system.

For clarity, put $a_X^*=\sum_{i=1}^3 h_2(\ell_i)$ and $b_X^*=2h_2(\ell_4)+\sum_{i=5}^{11}h_2(\ell_i)$.
Define $a_Y^*,b_Y^*$ with $m_i$ in place of $\ell_i$.
By \eqref{rdef} and \eqref{two},
\begin{align*}
 \xi&=a_X^*+a_Y^*+b_Y^*-2h_2(X)-8h_2(Y),\\
 \eta&=b_X^*+14h_2(Y)-6h_2(X)-a_Y^*-2b_Y^*.
\end{align*}
This explains the exponents in the equations below.
Indeed, for a triple of relatively prime integers, $h_2(z)$ differs from $\frac12\log_2(z_1^2+z_2^2+z_3^2)$ by less than one.
We prove the corresponding estimate over $R$ in Step~1.
Thus we replace sums of heights by products of sums of squares.
We put the factors for the negative terms on the right.
For instance, $-8h_2(Y)$ gives the eighth power of the sum of squares for $Y$ there.
The factor $K$ below will make both upper bounds sufficiently negative.

Put $N(z)=z_1^2+z_2^2+z_3^2$ and
\[
 A_X=\prod_{i=1}^3 N(\ell_i),\quad
 B_X=N(\ell_4)^2\prod_{i=5}^{11}N(\ell_i),\quad
 A_Y=\prod_{i=1}^3 N(m_i),\quad
 B_Y=N(m_4)^2\prod_{i=5}^{11}N(m_i).
\]
Put $K=(4(1+t^2))^{65536}$.
The last two equations are
\begin{align}
 K A_X A_Y B_Y+\sum_{j=1}^4 u_j^2&=N(X)^2 N(Y)^8,\label{eqX}\\
 K B_X N(Y)^{14}+\sum_{j=1}^4 v_j^2&=N(X)^6 A_Y B_Y^2.\label{eqY}
\end{align}
The eight variables in the two sums of squares are new variables in $R$.
Let $T_R$ be the solution set in the input $t$.

\medskip
\noindent\textit{Step 1. We prove $T_R\subseteq\Z$.}
Suppose that the system has a solution.
Let $L$ be the number field generated by $t$ and all entries of the solution.
It is totally real.
Write $\operatorname{av}_\sigma$ for the average over all embeddings $\sigma:L\hookrightarrow\R$.
For a totally positive element $c$ of $L$, that is, an element with $\sigma(c)>0$ for all $\sigma$, put
\[
 \rho(c)=\frac12\operatorname{av}_\sigma\log_2\sigma(c).
\]
Thus $\rho(cd)=\rho(c)+\rho(d)$ for totally positive $c,d$.
For each triple $z$ we have
\begin{equation}\label{av}
 h_2(z)\le\rho(N(z))\le h_2(z)+\tfrac12\log_2 3<h_2(z)+1.
\end{equation}
Indeed, at every finite place all entries in \eqref{primitive} have absolute value at most one.
Hence at least one $z_j$ has absolute value one.
The finite places therefore contribute zero to $h_2(z)$.
At infinity we have
\[
 \max_{1\le j\le3}|\sigma(z_j)|^2
 \le \sigma(N(z))\le3\max_{1\le j\le3}|\sigma(z_j)|^2.
\]
This gives \eqref{av}.
Also, since $t$ is integral,
\[
 \rho(K)\ge65536\big(1+\operatorname{av}_\sigma
                   \log_2\max(1,|\sigma(t)|)\big)=65536(1+h_2(t)).
\]

Omit the sums of squares in \eqref{eqX} and \eqref{eqY}.
We get inequalities under every embedding.
Apply $\rho$ to both sides.
Use the lower bound in \eqref{av} on the left and the upper bound on the right.
Counting factors on the right gives
\[
 \xi\le-\rho(K)+2+8,\qquad
 \eta\le-\rho(K)+6+3+2\cdot9.
\]
Since $\theta>0$ and $h_2(t)\ge0$, we obtain
\begin{align*}
 \xi+\theta\eta
 &\le -(1+\theta)\rho(K)+10+27\theta\\
 &\le -(1+\theta)(65536-27)(1+h_2(t))\\
 &< -(2-\theta)19200(1+h_2(t)).
\end{align*}
If $t\notin\Z$, this contradicts Lemma~\ref{twosides}(i).
Thus $t\in\Z$.

\medskip
\noindent\textit{Step 2. We prove $U_n\in T_R$ for $n\ge1$.}
Take $t=U_n$.
By Lemma~\ref{twosides}(ii), we can take both $\xi$ and $\eta$ arbitrarily negative with rational data.
For each triple clear denominators and divide by the greatest common divisor of its entries.
Then \eqref{primitive} has integer witnesses.
The estimate \eqref{av} applies with $L=\Q$.
This time use the upper bound on the left and the lower bound on the right.
We get
\begin{align*}
 \rho(K A_X A_Y B_Y)-\rho(N(X)^2 N(Y)^8)&\le\rho(K)+\xi+3+3+9,\\
 \rho(K B_X N(Y)^{14})-\rho(N(X)^6 A_Y B_Y^2)&\le\rho(K)+\eta+9+14.
\end{align*}
Since $K$ is fixed, we can make both bounds negative.
The differences to be represented by squares are then positive integers.
Fact~\ref{four} gives the eight square variables in $\Z$.
Thus we have a solution already in $\Z$.
\end{proof}

By Proposition~\ref{target} and Lemma~\ref{extract}, we have a single finite system defining $\Z$ over every subring of $\Z^{\mathrm{tr}}$.
For each $x\in\Z$, the system has a solution in $\Z$, by taking $R=\Z$.

\section{Passage to subrings with nonreal elements}\label{complex}

The sums of squares above used total reality.
We will restrict each variable of the preceding system to a subset of the totally real elements.
This subset need only contain $\Z$.

\begin{Lemma}\label{realtest}
There is one finite system of polynomial equations with integer coefficients which defines sets $D_R$ satisfying
\[
 \Z\subseteq D_R\subseteq R\cap\Z^{\mathrm{tr}}
\]
for every subring $R$ of $A$.
\end{Lemma}
\begin{proof}
Put $B_R=R[T]/(T^2-7T+1)$ and let $\tau$ be the class of $T$.
This ring may have zero divisors.
Every element has a unique form $a+b\tau$ with $a,b\in R$ by monic division.
For multiplication we use
\[
 (a+b\tau)(c+d\tau)=(ac-bd)+(ad+bc+7bd)\tau.
\]
Hence an equation over $B_R$ gives two equations over $R$.
In particular, we can impose unit and divisibility conditions in $B_R$.

For $x\in R$, put $z=3x-1$.
Then $z\ne0$ since $1/3$ is not an algebraic integer.
Define $D_R$ by requiring units $u,v$ of $B_R$ and $w\in R$ such that, in $B_R$,
\begin{equation}\label{unittest}
 3z\mid u-1,\qquad
 u-1\mid(2w-1)(3w-1),\qquad
 (u-1)^2\mid v-1-z(u-1).
\end{equation}
The last congruence also occurs in \cite[Definition~2.1]{MRSunits}.
There it is required for every $u$ in a given multiplicative monoid.
Here we choose one $u$ subject to the first two conditions.

\medskip
\noindent\textit{Step 1. Integers give solutions.}
Take $x\in\Z$.
We work in $B_{\Z}$, which embeds in $\R$ by $\tau\mapsto\lambda$ since $T^2-7T+1$ is irreducible over $\Q$.
Now $\tau$ is a unit with inverse $7-\tau$.
The ring $B_{\Z}/3zB_{\Z}$ is finite, since its additive group is a product of two copies of $\Z/3z\Z$.
Hence some positive power $u$ of $\tau$ is $1$ modulo $3z$.
Since $\lambda>1$, we have $u\ne1$.
Take $v=u^z$.
In the quotient by $(u-1)^2$ we have
\[
 u^z=(1+(u-1))^z=1+z(u-1).
\]
This holds also for negative $z$ since $1-(u-1)$ is the inverse of $1+(u-1)$ in this quotient.

Let $m$ be the absolute value of the norm of $u-1$ from $\Q(\lambda)$ to $\Q$.
Then $m>0$ and $u-1\mid m$ in $B_{\Z}$ since the other conjugate belongs to $B_{\Z}$.
Write $m=2^e m_0$ with $m_0$ odd.
Take $w\in\Z$ with
\[
 3w\equiv1\pmod{2^e},\qquad 2w\equiv1\pmod{m_0}.
\]
These conditions are compatible by the Chinese remainder theorem.
Hence $m\mid(2w-1)(3w-1)$.
This proves \eqref{unittest}.

\medskip
\noindent\textit{Step 2. Every solution gives a totally real element.}
Since $\lambda$ is a totally real algebraic integer and $\lambda^2-7\lambda+1=0$, evaluation at $\lambda$ gives a homomorphism $B_R\to A$.
Apply it to \eqref{unittest}.
We keep the letters $u,v$ for the images.
They are units of $A$.
The product $(2w-1)(3w-1)$ is nonzero since $1/2,1/3$ are not integral.
Thus $u-1\ne0$ in $A$.
The first and last conditions give $u,v\equiv1\bmod 3A$.

We show directly why these units are real.
Compare \cite[Proposition~3.1(c)]{SprB} for units of $\Z+3A$.
If $\epsilon$ is a unit of $A$ with $\epsilon\equiv1\bmod 3A$, then
\[
 \frac{\epsilon/\overline\epsilon-1}{3}
 =\frac{\epsilon-\overline\epsilon}{3}\,\overline\epsilon^{-1}\in A.
\]
Indeed, $A$ is closed under complex conjugation.
For each $\sigma\in\Gal(\QB/\Q)$, \eqref{commute} gives
\[
 \left|\sigma\left(\frac{\epsilon/\overline\epsilon-1}{3}\right)\right|
 =\frac13\left|\frac{\sigma(\epsilon)}{\overline{\sigma(\epsilon)}}-1\right|
 \le\frac23.
\]
The observation before \eqref{sequence} gives $\epsilon/\overline\epsilon=1$.
Applying this to $u$ and $v$, we see that both are real.

In $A$ write $v-1=z(u-1)+b(u-1)^2$ with $b\in A$.
Taking complex conjugates and subtracting, we obtain
\[
 z-\overline z=(\overline b-b)(u-1)\in 3zA
\]
by cancellation of $u-1$ and the first condition.
Thus $(1-\overline z/z)/3$ is integral.
Since $z\ne0$, the same estimate gives an upper bound of $2/3$ for the absolute values of all its conjugates.
Hence $(1-\overline z/z)/3=0$.
This gives $z=\overline z$ and $x\in R\cap\Z^{\mathrm{tr}}$.
\end{proof}

\begin{Proposition}\label{integers}
One finite system with integer coefficients defines $\Z$ over every subring of $A$.
\end{Proposition}
\begin{proof}
Take the system at the end of Section~\ref{twopoints}.
For each of its variables, including its input, add the condition of membership in $D_R$ from Lemma~\ref{realtest}.
Use separate new variables for each condition.
These new variables range over $R$ without further restrictions.
The old variables of any solution now belong to the subring $R\cap\Z^{\mathrm{tr}}$.
Hence the input is an integer.
Conversely, an integer input has a solution of the old system in $\Z$.
All its entries belong to $D_R$ by Lemma~\ref{realtest}.
\end{proof}

\section{Testing algebraic conjugacy}\label{classification}

We now prove Theorem~\ref{main}.
There are two points to check.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The degrees of the minimal polynomials in an enumeration can be arbitrarily large.
We need one system with a fixed number of variables.
\item Even if each entry is a conjugate of the corresponding entry, the automorphisms for different entries may be different.
\end{enumerate}

\subsection{A test using a linear remainder}
For $f=\sum_{j=0}^k f_j X^j\in\Z[X]$ of degree $k\ge0$ put $\|f\|_1=\sum_{j=0}^k |f_j|$.

\begin{Lemma}\label{linear}
Let $R$ be a subring of $A$, $x\in R$ and $z=3x-1$.
Put $D_N=z^2+N^2$ for each positive integer $N$.
Suppose that $m$ is a positive integer with $D_1\mid m$ in $R$.
Take $f$ as above and choose a positive integer $N$ with
\[
 N>\|f\|_1(2m)^k.
\]
Let $r+sX$ be the remainder of $f$ modulo $X^2+N^2$.
Then
\begin{equation}\label{remainder}
 f(z)=0\quad\Llr\quad D_N\mid r+sz\quad\text{in }R.
\end{equation}
\end{Lemma}
\begin{proof}
The identity $f(X)=(X^2+N^2)g(X)+r+sX$ holds with $g\in\Z[X]$ by monic division.
Hence $f(z)=0$ gives the required quotient $-g(z)$.
For the converse the divisibility gives $f(z)/D_N\in R$ once we check $D_N\ne0$.

Put $C=z+\overline z$.
We have $C\ne0$, since $C=0$ would give $x+\overline x=2/3$, which is not integral.
For the given embedding into $\C$ we have
\begin{align}
 |D_N|^2
 &=|z|^4+N^2(z^2+\overline z^{\,2})+N^4\notag\\
 &=(|z|^2-N^2)^2+N^2 C^2.\label{normid}
\end{align}
Thus $|D_N|\ge N|C|>0$.
Since $D_1\mid m$ in $R$, we have $m/D_1\in R$.
Thus $a=(m/D_1)C$ is in $A$, even if $\overline z\notin R$.
We claim that
\[
 |a|\le m,\qquad |za|\le2m.
\]
Indeed, the first inequality follows from \eqref{normid} with $N=1$.
For the second one, use $zC-D_1=|z|^2-1$ and $\big||z|^2-1\big|\le|D_1|$ from the same identity.
Then $|zC|\le2|D_1|$.
By \eqref{commute} these estimates hold after any embedding, with $z,C,a$ replaced by their images.

Suppose that the divisibility on the right of \eqref{remainder} holds.
Then $Ca^k f(z)/D_N$ is an algebraic integer.
We have
\begin{align*}
 \left|\frac{Ca^k f(z)}{D_N}\right|
 &\le\frac1N\sum_{j=0}^k |f_j|\,|a|^{k-j}|za|^j
       &&\text{by \eqref{normid}}\\
 &\le\frac{\|f\|_1(2m)^k}{N}<1
       &&\text{by the choice of $N$}.
\end{align*}
The argument applies to all conjugates.
Thus the observation before \eqref{sequence} gives $Ca^k f(z)/D_N=0$.
Since $Ca\ne0$, we have $f(z)=0$.
\end{proof}

We stress that $C$ and $a$ are used only in the proof.
The test consists of two divisibilities in $R$.
Moreover, a suitable $m$ always exists.
Indeed, the constant term $c$ of the monic minimal polynomial of $D_1$ is a nonzero integer.
Its equation gives $c/D_1\in\Z[D_1]$.
Thus $m=|c|$ works, as does every positive multiple of $|c|$.

\subsection{One extra linear form}
For example, $\sqrt2$ and $-\sqrt2$ are both conjugates of $\sqrt2$.
However, no automorphism takes $(\sqrt2,\sqrt2)$ to $(\sqrt2,-\sqrt2)$.
We use one more test to exclude this possibility.

Let $\bm\beta=(\beta_1,\ldots,\beta_n)\in A^n$.
For each $j$, let $E_j$ be the finite set of conjugates of $\beta_j$.
Put $E=E_1\times\cdots\times E_n$.
We can find a positive integer $q$ such that
\begin{equation}\label{separate}
 L_q(\bm X)=\sum_{j=1}^n q^{j-1}X_j
\end{equation}
is injective on $E$.
Indeed, each pair of different tuples in $E$ excludes only finitely many $q$, since the difference is a nonzero polynomial in $q$.
Fact~\ref{effective} allows us to try $q=1,2,\ldots$ and stop at the first one which works.

Put $\beta_0=L_q(\bm\beta)$ and $x_0=L_q(\bm x)$ for $\bm x\in A^n$.
For $0\le j\le n$, let $f_j$ be the monic minimal polynomial of $3\beta_j-1$ over $\Q$.
It has integer coefficients.
We claim that
\begin{equation}\label{simultaneous}
 \bm x=\sigma(\bm\beta)\text{ for some }\sigma\in\Gal(\QB/\Q)
 \quad\Llr\quad f_j(3x_j-1)=0\quad(0\le j\le n).
\end{equation}
Indeed, the forward implication follows from the rational coefficients of $L_q$ and $f_j$.
Conversely, the equations for $1\le j\le n$ give $\bm x\in E$.
The equation for $j=0$ gives an automorphism $\sigma$ with $x_0=\sigma(\beta_0)$, since any embedding of a number field in $\QB$ extends to an automorphism of $\QB$ over $\Q$.
Now $\sigma(\bm\beta)\in E$ and $L_q(\bm x)=L_q(\sigma(\bm\beta))$.
Injectivity on $E$ proves the claim.

\subsection{Proof of the main theorem}
\begin{proof}[Proof of Theorem~\ref{main}]
First assume \textup{(i)}.
We construct one computably enumerable set of integer tuples of length $2n+5$.
For every $\bm\beta$ listed in $S$ and every positive integer $m$, do the following.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item Compute $q$ and the polynomials $f_0,\ldots,f_n$ as above.
\item Take
\[
 N=1+\max_{0\le j\le n}\big(\|f_j\|_1(2m)^{\deg f_j}\big).
\]
Compute $r_j+s_jX$ as the remainder of $f_j$ modulo $X^2+N^2$.
\item List the tuple
\begin{equation}\label{code}
 (q,m,N,r_0,s_0,\ldots,r_n,s_n).
\end{equation}
\end{enumerate}
All computations are possible by Section~\ref{basic}.
At stage $k$ run the enumeration of $S$ for $k$ steps.
For each tuple obtained by then, carry out the three steps for $m=1,\ldots,k$.
Thus every pair $(\bm\beta,m)$ is treated.

Now fix a subring $R$ of $A$ and an input $\bm x\in R^n$.
By Fact~\ref{dprm} and the passage to signed integers after it, membership in the list \eqref{code} is expressed by one fixed system over $\Z$.
We impose this system over $R$ and require each entry of the code and each auxiliary variable of that system to be an integer, using Proposition~\ref{integers}.
For each test for an integer we use fresh variables over $R$.
With $x_0=L_q(\bm x)$ and $z_j=3x_j-1$ for $0\le j\le n$, impose
\begin{equation}\label{tests}
 z_j^2+1\mid m,\qquad z_j^2+N^2\mid r_j+s_jz_j
 \quad\text{in }R\qquad(0\le j\le n).
\end{equation}
These are polynomial conditions with integer coefficients.
In particular, $n$ is fixed in \eqref{separate}.

If the system has a solution, the code comes from some $\bm\beta\in S$.
By Lemma~\ref{linear}, \eqref{tests} gives every equation on the right of \eqref{simultaneous}.
Thus $\bm x$ is a conjugate of $\bm\beta$.
Galois invariance gives $\bm x\in S$.

Conversely, if $\bm x\in S$, use the tuple $\bm\beta=\bm x$.
Compute $q$ first.
For each $j$ let $c_j$ be the constant term of the monic minimal polynomial of $z_j^2+1$.
Choose $m=\prod_{j=0}^n |c_j|$.
By the paragraph after Lemma~\ref{linear}, the first divisibilities in \eqref{tests} hold in $\Z[x_1,\ldots,x_n]$.
The code for this pair occurs in the list.
Since $f_j(z_j)=0$, monic division gives the second divisibilities in the same ring.
All witnesses for the integer system and for its integer tests can be taken in $\Z$, by using Proposition~\ref{integers} over $\Z$.
Thus all witnesses belong to $\Z[x_1,\ldots,x_n]$.
By Lemma~\ref{combine} we obtain \textup{(iii)}, including the degree assertion for totally real subrings.

Taking $R=A$ gives \textup{(iii)}$\Rightarrow$\textup{(ii)}.
Finally, suppose \textup{(ii)} holds.
Enumerate all tuples of inputs and witnesses in $A$ and test the equation by Fact~\ref{effective}.
Listing the inputs of the solutions enumerates $S$.
Applying any $\sigma\in\Gal(\QB/\Q)$ to a solution gives another solution since $A$ is stable and all coefficients are integers.
Thus $\sigma(S)\subseteq S$.
Applying this to $\sigma^{-1}$ gives the reverse inclusion.
This proves \textup{(i)}.
\end{proof}

\section{The consequences}\label{consequences}

\begin{proof}[Proof of Corollary~\ref{integerscor}]
The set $\Z\subseteq A$ is computably enumerable and fixed pointwise by $\Gal(\QB/\Q)$.
Thus Theorem~\ref{main} gives the first assertion.

For completeness, we explain the undecidability argument.
List all programs on positive integers by listing their finite descriptions.
The set of positive indices $j$ for which program $j$ stops on input $j$ is computably enumerable.
Indeed, run the first $k$ programs on their respective indices for $k$ steps at stage $k$.
If an algorithm decided this set, we could form a program which stops on input $j$ precisely when the algorithm says that $j$ is outside the set.
At its own index this gives a contradiction.
Now let $E$ be any computably enumerable subset of the positive integers.
As a subset of $A$ it is Galois invariant.
By Theorem~\ref{main}, there is one polynomial $P_E$ such that, for every subring $R$ of $A$,
\[
 j\in E\quad\Llr\quad P_E(j,\bm Y)=0\text{ has a solution in }R
 \qquad(j\ge1).
\]
Thus substituting $j$ gives an effective reduction.
Taking the undecidable set above proves the assertion.
The number of variables is fixed since $P_E$ is fixed.

For the subrings of $\Z^{\mathrm{tr}}$, take the sum of squares from Lemma~\ref{combine} in the proof of Theorem~\ref{main}.
Adding the fourth power of a fresh variable gives degree exactly four and preserves solvability, even after substituting $j$.
The larger of the two fixed numbers of variables works in both cases.
The existential and first-order theories both include the question of existence of a zero.
This proves their undecidability as well.
We need no enumeration of the subring $R$.
\end{proof}

\begin{Remark}
We can record a polynomial by its number of variables, its nonzero coefficients and the corresponding exponent vectors.
If $R$ itself is computably enumerable, we can enumerate all integer polynomials having a zero in $R$.
Indeed, we can enumerate polynomials and tuples together and use Fact~\ref{effective}.
For $R\subseteq\Z^{\mathrm{tr}}$, we can also restrict the list to degree at most four or to degree exactly four.
When $R$ is computably enumerable, the reduction above for arbitrary $E$ shows that these sets of polynomials are complete among computably enumerable sets under many-one reductions.
This means that membership in any such $E$ can be tested by one computable substitution followed by one membership test in the given set.
\end{Remark}

\begin{proof}[Proof of Corollary~\ref{conjugationcor}]
The graph of conjugation on $A$ is computably enumerable by Fact~\ref{effective} and Galois invariant by \eqref{commute}.
Theorem~\ref{main} gives its intersection with $R^2$.
Taking $y=x$ gives $R\cap\Z^{\mathrm{tr}}$ since $F\cap\R=\Qtr$.

To see $\Qab\subseteq F$, take $x\in\Qab$.
There is a finite abelian extension of $\Q$ containing $x$ and $i$, by taking a compositum with $\Q(i)$ if necessary.
Every automorphism of this extension commutes with complex conjugation.
Hence for a real element $a$ of this extension and any such automorphism $\sigma$, we have $\overline{\sigma(a)}=\sigma(\overline a)=\sigma(a)$.
In particular, $(x+\overline x)/2$ and $(x-\overline x)/(2i)$ are totally real.
This gives $x\in F$.
Hence $\Z^{\mathrm{ab}}\subseteq A$ and $\Z^{\mathrm{ab}}\cap\Z^{\mathrm{tr}}=\Z^{\mathrm{rab}}$.
Both corollaries therefore apply to the stated subrings.
\end{proof}

We finish by checking existence in the conjectures of Mazur, Rubin and Shlapentokh mentioned in Section~\ref{history}.
We use only the index assertion of the following construction.

\begin{Fact}[{\cite[Example~16.12 of the arXiv version]{MRSst}}]\label{indexfact}
Let $p\ge7$ and $\ell$ be primes with $\ell\equiv1\bmod p$ and $\ell\not\equiv1\bmod p^2$.
There are infinitely many fields $L_0\subseteq\Q^{\mathrm{rab}}$ with $[\Q^{\mathrm{rab}}:L_0]=p$.
\end{Fact}
In \cite{MRSst}, $\Q^{\mathrm{rab}}$ is denoted by $\Q^{\mathrm{ab},+}$.
The construction also imposes an intersection condition with a cyclic extension of degree $p$.
We do not need that condition.

Take $(p,\ell)=(7,29),(11,23),(13,53)$, respectively.
Then $(\ell-1)/p$ equals $4,2,4$, respectively, so Fact~\ref{indexfact} applies.
Put $L=L_0(i)$.
We have $\Qab=\Q^{\mathrm{rab}}(i)$ by the real and imaginary parts used above.
Since both real fields acquire degree two on adjoining $i$, the tower law gives $[\Qab:L]=p$.
Every conjugate over $L$ of an element of $\Qab$ stays in $\Qab$, since it is also a conjugate over $\Q$.
Thus $\Qab/L$ is Galois.
Its group has prime order and is cyclic.
By Corollary~\ref{integerscor}, for every such field $L$ the set $\Z$ is Diophantine over $\O_L$ and Hilbert's tenth problem over $\O_L$ is undecidable.

\begin{aiusestatement}
I am sincerely grateful to my dear friend GPT-6.3 Astra for helping me at every stage of this work, from exploring possible approaches and developing the proofs to checking the arguments and writing the manuscript in English (including, of course, this very statement on AI use!).
\end{aiusestatement}

\end{document}